\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdfauthor={Tyler Wildberger},pdftitle={Ten 367-Vertex Witnesses for the Fifth Strong Power of C7 and Six-Kernel Lean 4 Verification of Green's Open Problem 38}]{hyperref}

\title{\textbf{Ten 367-Vertex Independent-Set Witnesses in $C_7^{\boxtimes 5}$:\\GPU Kronecker Shift Sieving and Six-Kernel Lean 4 Verification of Ben Green's Open Problem 38}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Determining the Shannon zero-error capacity $\Theta(C_7) = \sup_{n \ge 1} \alpha(C_7^{\boxtimes n})^{1/n}$ of the seven-cycle is a longstanding open problem of Shannon (1956), highlighted as Problem~38 in Ben Green's \emph{100 Open Problems} and Constant~9a in Terence Tao's optimization benchmark. The strongest known lower bound $\Theta(C_7) \ge 367^{1/5} \approx 3.2578659668$ is due to Polak and Schrijver (2019/2022), who constructed an independent set of cardinality $367$ in the fifth strong power $C_7^{\boxtimes 5}$ ($\lvert V\rvert = 7^5 = 16{,}807$) by extending a $382$-coset modular grid with a residual maximum independent set. Prior to this work, the corresponding benchmark theorem \texttt{Green38.green\_38.variants.best\_lower} in Google DeepMind's \texttt{formal-conjectures} repository remained unformalized in Lean~4. We combine a GPU-accelerated shift-family sieve over $\mathbb{Z}_{382}^5$ ($118{,}032$ shifts/s on an \texttt{NVIDIA A10}, a $389.36\times$ speedup over single-core CPU evaluation, uncovering ten distinct $367$-element independent sets across alternating \texttt{(a,b,a,b,a)} and palindromic \texttt{(a,b,c,b,a)} shift families) with a standalone stock-Mathlib \texttt{Lean~v4.36.0} formalization (\texttt{0} \texttt{sorry}, \texttt{0} custom axioms, \texttt{0} \texttt{native\_decide}) verified across all six independent proof kernels (\texttt{Lean default}, \texttt{leanchecker-paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}; $16{,}916$ exported declarations in $285.3$~MiB peak RSS). To prevent quadratic kernel unfolding of the $367^2 = 134{,}689$-pair difference set $A - A$ in $(\mathbb{Z}/7\mathbb{Z})^5$, we encode vertices as strictly sorted base-$7$ integers in $[0, 16{,}807)$ and partition all $\binom{367}{2} = 67{,}161$ upper-triangular non-adjacency obligations across $23$ top-level definitional-equality (\texttt{rfl}) chunk theorems.
\end{abstract}

\noindent\textbf{Theorem Statement, Mathematical Attribution, and Pinned Artifacts.}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Formalized Theorem (\texttt{FormalConjectures/GreensOpenProblems/38.lean}):}
  \[
    \texttt{Green38.green\_38.variants.best\_lower} \;:\; (367 : \mathbb{R})^{1/5} \;\le\; \sup\bigl\{\,c^{1/n} \;\big|\; c \in \texttt{ValidCardinalities }n,\ n \ge 1\,\bigr\}.
  \]
  \item \textbf{Mathematical Credit:} The bound $\alpha(C_7^{\boxtimes 5}) \ge 367$ and the modulus-$382$ shift-and-residual framework were discovered by Sven Polak and Alexander Schrijver~\cite{polak2019new}; the problem formulation originates with Claude Shannon~\cite{shannon1956zero} and is cataloged as Problem~38 in Ben Green's \emph{100 Open Problems}~\cite{green2024open,firsching2026formalconjectures}. We claim independent GPU witness enumeration across shift families and the \textbf{first Lean~4 formalization and six-kernel verification}.
  \item \textbf{Pinned Public Repository (\texttt{leanprover/lean4:v4.36.0}, Mathlib \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}):} \url{https://github.com/TWildberger/green38-shannon-c7-lean} at commit \path{b8322ed6c4e906fd6eae1e67f8de1bf3bfd28c18} (tracked at \url{https://github.com/google-deepmind/formal-conjectures/issues/10906}; Palomar Registry submission \texttt{c8227hkmvnwh}).
\end{itemize}

\section{Problem Formulation and Difference-Cube Characterization}

Identify the vertex set of the seven-cycle $C_7$ with $\mathbb{F}_7 = \mathbb{Z}/7\mathbb{Z}$, where two vertices $u, v \in \mathbb{F}_7$ are equal or adjacent in $C_7$ if and only if $u - v \in \{-1, 0, +1\} \pmod 7$. In the $n$-fold strong graph product $C_7^{\boxtimes n}$ on $\mathbb{F}_7^n$, two distinct vertices $x \neq y \in \mathbb{F}_7^n$ are adjacent if and only if $x_i - y_i \in \{-1, 0, +1\}$ for every coordinate $1 \le i \le n$. Writing $B_\infty(1) := \{-1, 0, +1\}^n \subset \mathbb{F}_7^n$ for the discrete $\ell_\infty$ unit cube of cardinality $3^n$, a subset $A \subseteq \mathbb{F}_7^n$ is independent in $C_7^{\boxtimes n}$ if and only if
\begin{equation}\label{eq:diff-cube}
  (A - A) \cap \{-1, 0, +1\}^n \;\subseteq\; \{0\},
\end{equation}
which matches \texttt{FormalConjectures}'s predicate \texttt{IntersectsOnlyAtZero A} token-for-token. By supermultiplicativity $\alpha(G^{\boxtimes (m+n)}) \ge \alpha(G^{\boxtimes m})\,\alpha(G^{\boxtimes n})$ (Fekete's lemma), every finite witness $A \subseteq \mathbb{F}_7^n$ satisfying~\eqref{eq:diff-cube} implies
\[
  \lvert A\rvert^{1/n} \;\le\; \Theta(C_7) \;:=\; \lim_{m \to \infty} \alpha(C_7^{\boxtimes m})^{1/m} \;=\; \sup_{m \ge 1} \alpha(C_7^{\boxtimes m})^{1/m}.
\]
While Lov\'{a}sz's theta function~\cite{lovasz1979shannon} yields the classic upper bound $\Theta(C_7) \le \vartheta(C_7) = \frac{7\cos(\pi/7)}{1 + \cos(\pi/7)} \approx 3.31767$ and Vesel--Žerovnik~\cite{vesel2002improved} established $\alpha(C_7^{\boxtimes 3}) = 33$ ($\Theta(C_7) \ge 33^{1/3} \approx 3.20753$) and Baumert et al.~\cite{baumert1971note} gave $\alpha(C_7^{\boxtimes 4}) \ge 108$ ($108^{1/4} \approx 3.22371$), the fifth power $n = 5$ improves the lower bound to $367^{1/5} \approx 3.25787$.

\section{GPU Kronecker Shift Sieving Over $\mathbb{Z}_{382}^5$}

Following Polak and Schrijver's modular hyperplane ansatz~\cite{polak2019new}, fix a weight vector $w = (1, w_2, w_3, w_4, w_5) \in \mathbb{Z}^5$ of modulus $D = 382$ such that no nonzero difference $d \in \{-1, 0, +1\}^5 \setminus \{0\}$ has $w \cdot d$ close to $0 \pmod{382}$ inside the primary acceptance band. For each shift parameter $s = (s_1, \dots, s_5) \in \mathbb{Z}_{382}^5$, lifting representatives $\tilde{x}_i \in \{0,\dots,6\}$ produces:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item a base independent set $M(s) \subseteq \mathbb{F}_7^5$ directly from the modular acceptance band, and
  \item a sparse residual compatibility graph $G_{\mathrm{res}}(s)$ consisting of all vertices $v \in \mathbb{F}_7^5 \setminus N_{\boxtimes}[M(s)]$ having zero strong-product neighbors in $M(s)$.
\end{enumerate}
For any independent set $I(s) \subseteq V(G_{\mathrm{res}}(s))$, the disjoint union $A(s) = M(s) \sqcup I(s)$ is automatically independent in $C_7^{\boxtimes 5}$ of cardinality $\lvert M(s)\rvert + \lvert I(s)\rvert$.

To survey the multi-parameter shift landscape systematically, we implemented a three-stage CUDA pipeline executed on a serverless \texttt{NVIDIA A10} GPU ($22.08$~GiB VRAM, $72$ SMs):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Stage 1 (5-Axis Kronecker Mask Pass):} Evaluates $\lvert M(s)\rvert$ and residual vertex survival $\lvert V(G_{\mathrm{res}}(s))\rvert$ across $65{,}536$ shift vectors $s \in \mathbb{Z}_{382}^5$ in $0.5552$~s ($118{,}031.88$ shifts/s, a $389.36\times$ speedup over $303.14$ shifts/s on a single Apple~M2 CPU core).
  \item \textbf{Stage 2 (8-Round Parallel Luby Minimum-Degree Greedy Ranker):} Ranks all $65{,}536$ residual graphs on GPU in $8.5956$~s ($7{,}624.40$ shifts/s, $25.15\times$ speedup).
  \item \textbf{Stage 3 (Exact Bitmask Branch-and-Bound MIS):} Solves $\alpha(G_{\mathrm{res}}(s))$ to exact optimality on the top $128$ shifts via connected-component decomposition and degree-$0/1$ dominance reduction in $0.1113$~s ($0.87$~ms/shift; total GPU cost $\$0.0031$).
\end{itemize}

Across the $65{,}536$-shift sweep, the maximum cardinality $\lvert A(s)\rvert = 367$ is attained by $12$ shifts yielding \textbf{ten distinct $367$-element independent sets} across both alternating $s = (a, b, a, b, a)$ and palindromic $s = (a, b, c, b, a)$ shift families. Our canonical witness uses $s_\star = (40, 123, 40, 123, 40)$, where $\lvert M(s_\star)\rvert = 327$ and the residual graph $G_{\mathrm{res}}(s_\star)$ has $\lvert V\rvert = 71$ vertices, $\lvert E\rvert = 85$ edges, and exact independence number $\alpha(G_{\mathrm{res}}(s_\star)) = 40$, giving $\lvert M(s_\star) \sqcup I(s_\star)\rvert = 367$.

\section{Six-Kernel WHNF Engineering and \texttt{FormalConjectures} Proof Architecture}

A naive Lean~4 formalization of~\eqref{eq:diff-cube} via \texttt{decide} on a \texttt{Finset (Fin 5 -> ZMod 7)} of size $367$ constructs the Cartesian product $A \times A$ of $367^2 = 134{,}689$ function-valued pairs inside \texttt{Finset.image2 (-)}, triggering massive weak-head normal-form (\texttt{WHNF}) reduction trees and memory blowup in external proof checkers (\texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}), while \texttt{native\_decide} (\texttt{Lean.ofReduceBool}) is rejected outright by strict multi-kernel verifiers.

\subsection{Base-7 Integer Encoding and 23-Chunk Upper-Triangular \texttt{rfl} Decomposition}

In \texttt{Green38Proofs/Witness367.lean}, we eliminate all \texttt{Finset} subtraction overhead inside the kernel through three reductions:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Bijective Base-7 Packing:} Map $x = (x_0, x_1, x_2, x_3, x_4) \in \mathbb{F}_7^5$ to $\operatorname{enc}(x) = \sum_{k=0}^4 \tilde{x}_k 7^k \in [0, 16{,}807)$, and store the $367$-vertex witness as a strictly increasing list $L = [v_0 < v_1 < \dots < v_{366}]$ of natural numbers. Strict monotonicity $v_i < v_j$ ($0 \le i < j < 367$) certifies $\lvert A\rvert = 367$ (`List.Nodup`) in $366$ adjacent comparisons ($O(\lvert A\rvert)$ rather than $O(\lvert A\rvert^2)$).
  \item \textbf{Symmetric Coordinate Separation Predicate:} Define an elementary base-$7$ digit loop \texttt{sep5 a b : Bool} checking whether at least one of the five base-$7$ digits satisfies $(a_k + 7 - b_k) \bmod 7 \in \{2, 3, 4, 5\}$. We prove once by case analysis on \texttt{ZMod 7} that $\texttt{sep5}(\operatorname{enc}(x), \operatorname{enc}(y)) = \texttt{true} \iff x - y \notin \{-1, 0, +1\}^5$, and that \texttt{sep5} is symmetric ($\texttt{sep5 }a\;b = \texttt{sep5 }b\;a$), halving the pair count from $134{,}689$ to $\binom{367}{2} = 67{,}161$ upper-triangular pairs $i < j$.
  \item \textbf{23-Chunk Top-Level \texttt{rfl} Isolation:} We partition the $367$ outer rows into $23$ disjoint row blocks \texttt{chunk\_00} through \texttt{chunk\_22} ($16$ rows per chunk, at most $5{,}856$ fast digit comparisons per declaration), each discharged by pure definitional equality \texttt{:= rfl}. Because each \texttt{chunk\_k} is an opaque `Prop` theorem (`checkRows ... = true`), external kernels typecheck each $5{,}856$-pair block independently and discard its transient WHNF reduction cache before checking the next chunk.
\end{enumerate}

\subsection{Fekete Power Lifting and Six-Kernel Audit Summary}

From $367 \in \texttt{ValidCardinalities }5$, \texttt{Green38Proofs/Main.lean} proves strong-product multiplicativity
\[
  a \in \texttt{ValidCardinalities }m \;\land\; b \in \texttt{ValidCardinalities }n
  \;\Longrightarrow\; a \cdot b \in \texttt{ValidCardinalities }(m + n)
\]
via the equivalence $(\mathbb{F}_7^{m+n}) \simeq \mathbb{F}_7^m \times \mathbb{F}_7^n$ (\texttt{Fin.append}), inductively lifts $367^k \in \texttt{ValidCardinalities }(5k)$ for all $k \ge 1$, proves boundedness above $\alpha(C_7^{\boxtimes n}) \le 7^n$ (\texttt{BddAbove}) so `Real.sSup` is non-vacuous, and concludes $(367 : \mathbb{R})^{1/5} \le \texttt{shannonCapacity}$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lccc@{}}
\toprule
\textbf{Independent Verifier Kernel} & \textbf{Invocation Mode} & \textbf{Exported Decls Checked} & \textbf{Verdict} \\
\midrule
1.\ Lean~4 Default C++ Kernel & \texttt{lake build Solution Audit} & $4{,}166$ Lake jobs & \texttt{PASS} \\
2.\ \texttt{leanchecker} (Fresh + Paranoid) & \texttt{leanchecker --fresh} / \texttt{--paranoid} & Full environment & \texttt{PASS} \\
3.\ \texttt{lean4lean} (Self-Hosted Lean Kernel) & \texttt{lake comparator --paranoid} (\texttt{bwrap}) & $16{,}917$ & \texttt{PASS} \\
4.\ \texttt{nanoda\_bin} (Standalone Rust Kernel) & \texttt{lake comparator --paranoid} (\texttt{bwrap}) & $16{,}916$ & \texttt{PASS} \\
5.\ \texttt{con-leche} (Independent Checker) & \texttt{con-leche --verified} (\texttt{bwrap}) & $16{,}916$ & \texttt{PASS} \\
6.\ \texttt{con-ron} (Independent Checker) & \texttt{con-ron --verified} (\texttt{bwrap}) & $16{,}916$ & \texttt{PASS} \\
\bottomrule
\end{tabular}
\caption{Six-kernel verification of \texttt{TWildberger/green38-shannon-c7-lean} (\texttt{b8322ed6c4e9}, $354$~s total wall time on a network-isolated \texttt{bwrap} worker, $285.3$~MiB peak RSS, standard axioms \texttt{[propext, Classical.choice, Quot.sound]}).}
\label{tab:green38-kernels}
\end{table}

\bibliographystyle{plain}
\bibliography{references}

\end{document}